\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\usepackage{lmodern,fullpage,microtype}
\usepackage{amsmath,amssymb,amsthm,thm-restate}
\usepackage{booktabs,tabularx,xcolor,tikz}
\definecolor{ink}{RGB}{18,59,115}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\boxproblem}[3]{%
  \begin{center}\fbox{\begin{minipage}{.96\linewidth}
  \smallskip\textsc{#1}\par\smallskip
  \begin{tabularx}{\linewidth}{@{}lX@{}}\textbf{Input}& #2\\
  \textbf{Task}& #3\end{tabularx}\smallskip
  \end{minipage}}\end{center}}
\newcommand{\nullstate}{\bot}
\newcommand{\LP}{\operatorname{LP}}
\newcommand{\cut}{\delta}
\newcommand{\sym}{\mathbin{\triangle}}
\newcommand{\req}{\mathcal R}
\title{A single-exponential algorithm for Edge Multicut}
\author{Tomohiro Koana\thanks{Graduate School of Information Science and Technology, The University of Tokyo, Japan.\newline Email: \texttt{tomohiro.koana@gmail.com}.}
\and Soh Kumabe\thanks{CyberAgent, Inc., Tokyo, Japan. Email: \texttt{kumabe\_soh@cyberagent.co.jp}.}}
\date{}
\hypersetup{pdfauthor={Tomohiro Koana and Soh Kumabe},
pdftitle={A single-exponential algorithm for Edge Multicut}}
\begin{document}
\maketitle

\begin{abstract}
We give a deterministic algorithm for \textsc{Edge Multicut} that finds a minimum multicut of size at most $k$, if one exists, in $2^{9k}N^{O(1)}$ time on inputs of length $N$.
This improves the $k^{O(k)}N^{O(1)}$ time bound obtained by reduction to \textsc{Vertex Multicut}.
\end{abstract}

\noindent\textbf{AI use.}
GPT-6 Pro generated the original proof of Theorem~\ref{thm:main}.
Codex (GPT-6) simplified the proof and wrote this manuscript.

\section{Introduction}

We study the following problem parameterized by the size of the cut.
The number of requests is unrestricted.

\boxproblem{Edge Multicut}
{A finite undirected graph $G=(V,E)$, a list $\req$ of pairs of vertices, and a nonnegative integer $k$.}
{Is there a set $F\subseteq E$ of size at most $k$ such that the endpoints of every pair in $\req$ lie in different components of $G-F$?}

\begin{restatable}{theorem}{mainresult}\label{thm:main}
There is a deterministic algorithm for \textup{\textsc{Edge Multicut}} that returns a minimum multicut if its size is at most $k$, and reports failure otherwise.
On an input of bit length $N$ the algorithm runs in $2^{9k}N^{O(1)}$ bit time and polynomial space.
It allows parallel unit edges listed separately.
\end{restatable}

Marx and Razgon~\cite{approx} gave a fixed-parameter $2$-approximation for \textsc{Edge Multicut} by reducing a compression problem to a variant of \textsc{Almost 2-Sat}.
Marx and Razgon~\cite{mr} and Bousquet, Daligault, and Thomass\'e~\cite{bdt} independently proved fixed-parameter tractability of exact Multicut.
For \textsc{Vertex Multicut}, Marx and Razgon obtained a running time of $2^{O(k^3)}N^{O(1)}$.
Combining their algorithm with the shadow removal procedure of Chitnis, Cygan, Hajiaghayi, and Marx~\cite{cchm} gives $k^{O(k^2)}N^{O(1)}$ time by the refined analysis in~\cite[p.~4]{chu}.
Chu, Liu, Lokshtanov, Peng, Tian, and Xiao~\cite[Theorem~1]{chu} reduced the running time to $k^{O(k)}N^{O(1)}$.
They asked whether \textsc{Edge Multicut} admits a single-exponential algorithm~\cite[p.~36]{chu}.
\Cref{thm:main} answers their question.

Anand, Lee, Long, and Saranurak~\cite[Theorem~1.4]{alls} studied the dependence on the input size.
For $M:=|V|+|E|+|\req|$, their randomized algorithm decides \textsc{Edge Multicut} in $f(k)M^{1+o(1)}$ time with high probability, for a function $f$ of $k$ alone.
Our bound concerns the dependence on $k$.

For completeness, the $k^{O(k)}N^{O(1)}$ bound for vertex deletion transfers to edge deletion without increasing $k$~\cite[p.~2]{chu}.
Create a vertex for each edge and $k+1$ copies of each original vertex.
Join each edge vertex to every copy of its two endpoints and request separation of all pairs of copies of each requested pair.
Deleting edge vertices simulates the corresponding edge deletions.
Conversely, after at most $k$ vertex deletions, every original vertex has a surviving copy.
A path avoiding the deleted edge vertices would lift through those copies.
This proves the reduction, with $k$ capped at the number of edges.

\paragraph{Proof idea.}
A multicut of size $k+1$ gives a set $T$ of at most $k+1$ vertices meeting every path between requested endpoints.
We seek a smaller cut.
Call a component left by this cut \emph{public} if it meets $T$ and name it by one of its vertices in $T$.
Trying subsets of $T$ suffices to guess the set of names.
The difficulty is to assign the other vertices to components.
In particular, a vertex can belong to a component disjoint from $T$.

We separate two questions about a vertex.
Which public names could it receive?
Can we leave it without a public name?
For the first question we use minimum cuts to reduce the list of names to at most two in \cref{sec:lists}.
We may have to repeat this step on a smaller set of vertices.
We keep every constraint imposed on a cut throughout the search.
To bound the size of the search tree we count only the cost on edges incident with the vertices still under consideration.

For the second question we construct a set of vertices allowed to remain unnamed.
Every vertex that needs this option must have it.
It suffices to withhold the option from a small set of other vertices.
We describe a family of sets with this guarantee using the boundaries of connected vertex sets.
The two answers together yield a Boolean optimization problem.
Its fractional optimum accounts for the increase in the minimum cuts during the list search.

\section{Compression and labels}\label{sec:labels}

We reject a request with identical endpoints, discard loops and cap $k$ at the number of edges.
Requests between components of the input can be discarded.
We solve the components in turn, subtracting each optimum from the remaining budget.
An isolated vertex requires no deletion.
All graphs and request lists are explicit.
We use binary logarithms and suppress factors polynomial in $N$ in $O^*(\cdot)$.

We use iterative compression~\cite{rsv}, adding edges as in the approximation algorithm of Marx and Razgon~\cite{approx}.
In a connected component, start at a single vertex and add the edges of a spanning tree in a connected order, introducing their new endpoints as we go.
Then add the remaining edges one at a time.
At each prefix impose the requests with both endpoints present.
If the preceding optimum has size $k'$, the new optimum lies between $k'$ and $k'+1$.
Indeed, the preceding solution together with the new edge is feasible, even when a new vertex is introduced.
It suffices to test whether a solution of size at most $k'$ exists and recover one if it does.
We stop when the optimum exceeds the available budget.
Thus, writing $k$ for the current test budget, we may assume that $G$ is connected and we have a multicut of size $k+1$.
We test $k=0$ directly.

Choose one endpoint of each edge of the supplied cut to form $T$.
Every path joining a requested pair meets $T$.
For a nonempty $W\subseteq T$, a labeling assigns to each vertex a state in $W\cup\{\nullstate\}$.
A state in $W$ is a \emph{public label}, and $\nullstate$ is the \emph{null state}.
We require that
\begin{enumerate}
\item each $i\in W$ receives label $i$, and each vertex in $T$ receives a public label, and
\item no requested pair has a common public label.
\end{enumerate}
The cost is the number of edges with different endpoint states.
We write $c(S)=|\cut(S)|$ for the number of edges with exactly one endpoint in $S$.

\begin{lemma}\label{lem:witness}
The minimum labeling cost over all $W$ is the minimum multicut size.
There is an optimal labeling in which each public class $X_i$ is connected and the null set $A$ satisfies
\[
 c(R)>c(A)\qquad\text{whenever } A\subsetneq R\subseteq V\setminus T.
\]
\end{lemma}
\begin{proof}
Deleting the disagreements leaves paths of constant state.
A path of public state between requested endpoints violates the second condition.
A null path between them avoids $T$, which is impossible.
Conversely, given a multicut, choose a representative from $T$ in each public component and label that component by its representative.
Give the remaining vertices the null state.
Every disagreement is a deleted edge, proving equality of the two minima.

Choose a minimum multicut maximizing the number of vertices disconnected from $T$.
Its labeling has connected public classes.
If we make $R\setminus A$ null, we save all edges from $R\setminus A$ to $A$ and add at most the edges from $R\setminus A$ to $V\setminus R$.
The cost increases by at most $c(R)-c(A)$.
The new labeling meets the two conditions and disconnects all of $R$ from $T$.
The choice of the multicut proves the strict inequality.
\end{proof}

Fix such a labeling for the analysis of a yes-instance.
Let $s=c(A)$ and let $d$ count edges joining different public classes.
We have
\[
 s+d\le k,\qquad
 \sum_{i\in W} c(X_i)=s+2d\le 2k-s=:\beta .
\]
The algorithm tries all $s\in\{0,\ldots,k\}$.
We call $S\subseteq V\setminus T$ \emph{strict} if all its proper supersets disjoint from $T$ have larger boundary.

\begin{lemma}\label{lem:components}
Every component of $G[A]$ is strict.
\end{lemma}
\begin{proof}
Identify a component with its vertex set $C$ and take $C\subsetneq R\subseteq V\setminus T$.
By submodularity of edge boundaries,
\[
 c(R)\ge c(R\cup A)-c(A)+c(R\cap A).
\]
The last term is at least $c(C)$ as no edge joins $C$ to $A\setminus C$.
If $R$ leaves $A$, the difference is positive by \cref{lem:witness}.
If $R\subseteq A$, the last term is $c(C)+c(R\setminus C)>c(C)$ by connectivity.
\end{proof}

\section{Reducing the lists of public labels}\label{sec:lists}

For disjoint sets $P,Q$ of vertices, a \emph{shore} is a set $S$ with $P\subseteq S\subseteq V\setminus Q$.
We call the vertices in $P$ positive pins and those in $Q$ negative pins.
The price is the minimum of $c(S)$ over these shores.

\begin{lemma}\label{lem:shore}
There is a unique largest minimum shore $M$, computable in polynomial time.
For $y\notin M\cup Q$, making $y$ negative preserves both $M$ and its price.
Making $y$ positive strictly increases the price, and the new largest minimum shore contains $M$.
\end{lemma}
\begin{proof}
For any sets $S,R$, the difference
\[
 c(S)+c(R)-c(S\cap R)-c(S\cup R)
\]
is twice the number of edges from $S\setminus R$ to $R\setminus S$.
Hence the union of any two minimum shores is minimum.
For computation, replace each edge by two opposite unit arcs and attach a source to $P$ and $Q$ to a sink by arcs of capacity $|E|+1$.
Augment integral flow along residual paths until none remains.
At most $|E|$ augmentations suffice.
The vertices unable to reach the sink in the residual graph form a source side with no outgoing residual arc.
Its cut capacity equals the flow value, and every minimum source side has this property by equality of flow and cut.
It follows that this side, with the source removed, is $M$.

The negative pin preserves $M$.
The positive pin excludes every old minimum.
For a new minimum $M'$ the intersection $M\cap M'$ is feasible for the old pins and the union $M\cup M'$ for the new ones.
The identity above forces both to be minimum for their respective pins.
Taking $M'$ largest proves the containment.
\end{proof}

\subsection{The search}

Fix $W$.
A vertex is \emph{optional} if it belongs to a specified set $U\subseteq V\setminus T$.
Only optional vertices may be null.
We will construct a family of choices for $U$ in \cref{sec:selector}.
During the search we use $U$ only to determine the state of vertices at the interface between successive rounds.

For every $i\in W$ maintain pins $P_i,Q_i$ on the whole graph, initially
$P_i=\{i\}$ and $Q_i=W\setminus\{i\}$.
Keep every pin once imposed.
To fix a vertex to a public state $i$, make it positive for $i$ and negative for all other labels.
To fix it to the null state, make it negative for all labels.
Discard a branch whenever it imposes inconsistent pins.
In particular a vertex cannot be positive for two labels.

Let $H$ be the set of vertices whose lists remain to be determined, initially $V$.
At the start of each round every positive pin is negative for every other label.
Every vertex in $V\setminus H$ adjacent to $H$ has a fixed state.

\paragraph{Growing the shores.}
For each label $i$, independently of the changes made to other labels in this round, compute its largest minimum shore $M_i$.
While there is an edge $xy$ with
\[
 x\in M_i,\qquad y\in H\setminus(M_i\cup Q_i),
\]
take the first such edge in a fixed order.
Branch on making $y$ positive or negative for $i$ and compute the new $M_i$.
The other labels receive no new pins from this test during growth.
Use fixed orders throughout.
Each test pins a new vertex for its label.

\paragraph{Recording the lists.}
At the end of growth put
\[
 L(v)=\{i\in W:v\in M_i\},\qquad J=\{v\in H: |L(v)|\ge 3\}.
\]
For $v\in H\setminus J$ store the list $D(v)=L(v)$ permanently.
The list may be empty.
If $J$ is empty, output the lists together with all pins, including those acquired in the last round.

\paragraph{Passing to the next round.}
Otherwise, for every positive pin, forbid all other labels at that vertex.
Fix each $v\in H\setminus J$ adjacent to $J$ to the null state if $v\in U$.
For $v\notin U$ branch on a label in $D(v)$, rejecting an empty choice.
Respect all pins in these operations.
Continue with $H=J$.
The former exterior neighbors that are still needed have already been fixed.

\subsection{A branch independent of the optional set}

Consider the optimal labeling of \cref{lem:witness} and its set $W$.
For analysis, answer every test for label $i$ by membership in $X_i$.
When passing to the next round prescribe the true state on the newly exposed vertices, leaving $U$ unspecified for now.
We refer to this sequence of choices as the \emph{witness branch}.

Every pin agrees with the labeling.
To see that the lists contain all true public labels, take $v\in H\cap X_i$ and follow a path in $X_i$ to $i$, stopping at the first vertex outside $H$ if there is one.
The last vertex is pinned to $i$.
Traversing this path backwards, a first edge leaving the final $M_i$ would be an available test.
Thus $i\in L(v)$.
This proves inductively that every prescribed public choice is available.

Let $\ell$ be the initial sum of prices.
In a round let $g_H$ be the increase in the sum during growth alone.
Write $\Delta=\sum_H g_H$ and let $\Lambda$ be the sum of prices at output.
As the pins only accumulate, and $X_i$ is feasible throughout the witness branch,
\begin{equation}\label{eq:price}
 \ell+\Delta\le\Lambda\le\sum_i c(X_i)\le\beta .
\end{equation}

\begin{lemma}\label{lem:charging}
The witness branch uses at most $\Delta$ positive tests, $\beta+2\Delta$ negative tests, $\Delta$ newly exposed vertices and $\Delta+1$ rounds.
\end{lemma}
\begin{proof}
Let $E_H$ be the edges with at least one endpoint in $H$.
Put $c_H(S)=|\cut(S)\cap E_H|$ and
\[
 b_H=\sum_i c_H(X_i),\qquad p_H=\sum_i c_H(M_i),\qquad q_H=c(J),
\]
using the final shores of this round.
The prices defining $g_H$ still count \emph{all} edges.
We claim that
\begin{equation}\label{eq:charge}
 q_H\le g_H,\qquad p_H\le g_H+b_H-b_J+q_H.
\end{equation}

At a vertex the memberships in the final shores form the set $L(v)$.
The total contribution of an edge $xy$ is $|L(x)\sym L(y)|$.
To compare with the entry prices, we may alter the memberships anywhere inside $H$ provided we respect the pins at entry.
All costs outside $E_H$ stay fixed.
The total saving on $E_H$ is therefore at most $g_H$.

First, within $H$ replace every membership set of size at least two by the empty set.
Every positive pin at entry has singleton membership by the prohibitions at entry.
Thus this replacement is feasible.
Exterior neighbors already have at most one membership.
The replacement cannot increase a symmetric difference, and saves at least one on every edge leaving $J$.
Indeed, on its other end a doubleton also disappears, a singleton was at distance at least two, and an empty set was at distance at least three.
This gives the first inequality.

Second, use the true memberships in $H\setminus J$ and the empty set on $J$.
Again there is no positive entry pin in $J$.
Exterior neighbors have their true memberships.
The cost on $E_H\setminus E_J$ is $b_H-b_J$, and on $E_J$ it is at most $q_H$.
This proves the second inequality.

Each positive test raises its price by at least one.
For a negative test the tested edge remains on the boundary of the final shore for that label by \cref{lem:shore}.
It cannot be tested again for this label in the round.
Thus the negative tests in the round number at most $p_H$.
Summing \eqref{eq:charge} over consecutive rounds telescopes the $b$ terms and gives
\[
 \sum_H q_H\le\Delta,\qquad \sum_H p_H\le b_V+2\Delta\le\beta+2\Delta.
\]
Every newly exposed vertex is incident with an edge leaving $J$.
In the first round the roots have singleton membership, so $J$ is a proper subset of $V$.
Thereafter $J$ remains a proper subset.
Whenever $J$ is nonempty, connectivity gives $q_H\ge1$.
These bounds also apply to each finite prefix of the witness branch, so the process terminates with the claimed number of rounds.
\end{proof}

Choose one endpoint of each edge between distinct public classes.
Let $B$ consist of these vertices together with every public vertex newly exposed on the witness branch.
Then
\begin{equation}\label{eq:target}
 |B|\le d+\Delta\le 3k,\qquad B\cap A=\varnothing .
\end{equation}
The branch defining $B$ used no information about $U$.
Consequently every choice with $A\subseteq U$ and $B\cap U=\varnothing$ permits this branch in the actual search.

\begin{lemma}\label{lem:leaves}
For fixed $W,s,U$ and a guess $0\le\Delta\le\beta-\ell$, the search can be restricted to polynomial depth and at most
\[
 (4/3)^\beta(128/9)^\Delta
\]
output leaves.
The restriction preserves the witness branch for the correct parameters and any $U$ as above.
Every output satisfies $\Lambda\ge\ell+\Delta$.
\end{lemma}
\begin{proof}
Enforce the four limits in \cref{lem:charging} on every branch.
Prune when the running sum of increases exceeds $\Delta$ and require equality at output.
The inequality for $\Lambda$ follows from retaining all pins.
For a binary test give weight $1/4$ to a positive choice and $3/4$ to a negative one.
Give weight $1/2$ to each of two possible public states at an exposure, and weight one to forced state choices.
Leaf weights sum to at most one, and each output has weight at least
\[
 4^{-\Delta}(3/4)^{\beta+2\Delta}2^{-\Delta}.
\]
The reciprocal gives the claimed bound.
The same lower bound holds at every prefix respecting the limits.
At each depth the weights sum to at most one, so even inspecting all rejected children takes only a polynomial factor more time.
Depth-first search uses polynomial space.
\end{proof}

\subsection{Why we count incident edges}\label{sec:example}

Fix $h\ge1$.
For $j=1,\ldots,h$ take a triangle $a_j b_j c_j$.
Join consecutive triangles by matching edges and extend the three rows to vertices $p,q,r$ on the left.
Write $a_0=p$, $b_0=q$ and $c_0=r$.
Attach a leaf to each of $p,q,r$.
Request the endpoints of the three leaf edges and of all triangle edges except $b_hc_h$.
Add the two requests $qc_h$ and $rb_h$.
See \cref{fig:rows}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.62cm,y=.83cm,every node/.style={font=\small},
  pt/.style={circle,fill=black,inner sep=1.65pt},
  req/.style={line width=1.15pt,draw=ink}]
\fill[ink!7,rounded corners] (1.72,-1.53) rectangle (4.58,1.53);
\foreach \x/\j in {1/1,2/2,4/h}{
  \draw[req] (\x,0)--(\x+.38,1)--(\x,-1);
  \ifnum\x=4 \draw (\x,0)--(\x,-1);\else\draw[req] (\x,0)--(\x,-1);\fi
  \node[pt,label=above:$a_{\j}$] at (\x+.38,1){};
  \node[pt,label=above left:$b_{\j}$] at (\x,0){};
  \node[pt,label=below:$c_{\j}$] at (\x,-1){};
}
\foreach \y/\name/\d in {1/p/.38,0/q/0,-1/r/0}{
  \draw (0,\y)--(2+\d,\y)--(2.66+\d,\y);
  \draw (3.34+\d,\y)--(4+\d,\y);
  \node at (3+\d,\y){$\cdots$};
  \node[pt,label=below left:$\name$] at (0,\y){};
}
\foreach \y in {-1,0,1}{
  \draw[req] (-.68,\y)--(0,\y);
  \node[pt] at (-.68,\y){};
}
\end{tikzpicture}
\caption{The blue edges have their endpoints requested. The two other requests use the bottom two rows. In round two, the vertices in the shaded suffix belong to all three minimum shores.}
\label{fig:rows}
\end{figure}

The $3h+2$ directly requested edges are forced.
After their deletion the path from $q$ to $c_h$ and the path from $r$ to $b_h$ have only $b_hc_h$ in common.
Deleting this edge also separates every earlier pair $b_j,c_j$.
Hence the optimum is unique and has size $k=3h+3$.

For the supplied cut use the forced edges together with $b_{h-1}b_h$ and $c_{h-1}c_h$.
These isolate $\{b_h,c_h\}$ from the earlier rows, so all requests are separated.
Choose $p,q,r$ on the leaf edges, each vertex of each earlier triangle once in cyclic order, $a_h$ on both forced edges of the last triangle, and the left endpoints of the two additional edges.
Thus $T$ consists of $p,q,r$, the earlier triangles and $a_h$.
In the optimum the representatives $p,q,r$ give the rows their names and the leaves are null.

In round $j\le h$, the first $j-1$ triangles are pinned to their rows.
For each label, these triangles cost $2(j-1)$ and the cheapest continuation leaves the suffix empty, at additional cost one.
The only positive step needed for that label requires the next vertex of its row.
The largest minimum shore then contains the entire suffix at additional cost two.
Indeed, a partial triangle costs at least two, and including the full suffix cuts just two matching edges at its entrance.
If every triangle is either full or empty, the required first triangle is full and the entrance already costs two.
In every minimum shore each leaf follows its neighbor.
Hence $J$ consists of triangles $j,\ldots,h$ and $g_H=q_H=3$.
Synchronizing the three positive pins fixes triangle $j$ for the next round.

The global final prices sum to $6j$ in round $j$.
In $E_H$ only the entrance and, from the second round on, the most recently pinned triangle contribute.
Thus $p_H$ is at most twelve even though the sum of the global prices over the rounds is quadratic in $h$.
The last round simply records the last triangle.
The edge $b_hc_h$ also illustrates why we want to withhold the null option from some public vertices.
Both its ends are outside $T$, and giving both the option would double its cost in the Boolean formulation below.

\section{Choosing the optional vertices}\label{sec:selector}

We first describe connected strict sets by short strings.
Marx~\cite{marx} introduced important separators.
The $4^b$ bound on the number of important separators of size at most $b$ between two fixed terminal sets is implicit in the branching algorithm of Chen, Liu, and Lu~\cite{cll,chu}.
We also branch at the boundary of a largest minimum shore.
For a connected strict set with boundary size exactly $b\ge 2$, we encode at most $b-2$ positive answers and $b-2$ negative answers.
The description has two uses.
It bounds the number of such sets containing any one vertex, and it lets us recover a set directly from its index even when the set of indices is large.

\begin{lemma}\label{lem:code}
Fix $u\notin T$.
At most one connected strict set containing $u$ has boundary size one.
For $b\ge2$ at most $D_b=4^{b-2}$ connected strict sets containing $u$ have boundary size $b$.
Each such set can be encoded by $2b-4$ bits given $u,b$, with polynomial-time decoding and rejection of invalid codes.
\end{lemma}
\begin{proof}
Let $C$ be such a set.
Start with positive pin $u$ and negative pins $T$.
At every step maintain pins agreeing with $C$ and compute the largest minimum shore $M$.
We have $M\subseteq C$.
Otherwise $M\cap C$ is feasible, whereas $c(M\cup C)>c(C)$ by strictness, contradicting submodularity.

Stop as soon as the price reaches $b$.
At this point $C$ is itself minimum, so $M=C$.
This happens at the start if $b=1$, since the initial price is at least one.
At smaller prices take the first edge from $M$ to an unpinned vertex outside $M$ and test whether the latter belongs to $C$.
Such an edge exists by connectivity of $G[C]$.
Pin the answer and repeat.

Each positive answer raises the price.
All negative test edges stay on the boundary of the current shore by \cref{lem:shore}.
Just before the last positive answer the price is at most $b-1$, and its test edge differs from every negative test edge.
Thus there are at most $b-2$ negative answers.
There are at most $b-2$ positive answers to encode as well.
Indeed, if the initial price is one and $b\ge2$, its unique boundary edge must lead into $C$, so the first answer is forced and omitted.
For initial price at least two the bound follows directly.

Use zero padding to the stated length and the fixed edge order for decoding.
Reject if the procedure gets stuck, overshoots, exhausts its bits prematurely, or gives a disconnected or non-strict set.
Strictness can be checked by taking the set itself as positive pins and $T$ as negative pins.
Its price must equal its boundary size and it must be the largest minimum.
Reject nonzero unused bits.
The tests are deterministic given the set, so it has a unique padded code.
\end{proof}

For a global index, take $u$ to be the least vertex of $C$ and check this during decoding.
This gives a space of $nD_b$ indices for size $b\ge2$, where $n=|V|$.
The bound $D_b$ on the number through any one vertex still applies by starting the encoding there.

\begin{lemma}\label{lem:one}
Every connected strict set $C$ of boundary size one avoids the set $B$ in \eqref{eq:target}.
\end{lemma}
\begin{proof}
Let $v$ be the endpoint outside $C$ of the unique boundary edge.
Every public vertex of $C$ reaches its representative through this edge.
Hence no edge incident with $C$ joins two different public classes.

Initially $C$ has no pin for any label.
In the absence of pins in $C$, every minimum shore agrees with $v$ throughout $C$.
Replacing a different choice by the state of $v$ would save an edge by connectivity.
Thus no growth test introduces a pin in $C$.
As long as $C$ and $v$ are active, they stay active or leave together.
In the latter case no vertex in $C$ can be adjacent to the remaining active set.
Thus no vertex of $C$ becomes newly exposed on the witness branch.
\end{proof}

\subsection{Small families of binary strings}

We use binary universal sets, following the splitting approach of Naor, Schulman, and Srinivasan~\cite{nss}.
We give the enumeration details to account for both time and space.
We use the elementary fact that, on a universe of size $a$, a polynomial-size family of maps to $m$ buckets can be enumerated so that each pair of distinct elements collides on at most a $1/m$ fraction of the maps.
Take a prime $p\ge\max\{a,m,2\}$ within twice this maximum by Bertrand's postulate, found by trial division.
Identify elements with distinct residues, apply all permutations $x\mapsto \alpha x+\gamma$ of the prime field with $\alpha\ne0$, and reduce the representatives in $\{0,\ldots,p-1\}$ modulo $m$.
The images of a distinct pair before reduction are uniform over ordered distinct pairs.
For a fixed first image at most $\lceil p/m\rceil-1\le(p-1)/m$ other images collide.
The same permutations can be used with several different moduli bounded by $p$.
Here the enumeration cost is polynomial in $a+m$.

\begin{lemma}\label{lem:binary}
For $0\le r\le k$, one can enumerate binary strings on $a$ positions so that every prescription of bits at at most $r$ distinct positions is realized.
The enumeration takes $2^{r+o(k)}(a+k)^{O(1)}$ time and polynomial space in $a+k$.
\end{lemma}
\begin{proof}
The empty prescription requires one string.
For $r>a$ replace $r$ by $a$.
At any node charged with $q\ge1$ target positions, first try all the maps above to $2q^2$ buckets.
Some map is injective on the target positions since the expected number of colliding pairs is less than one.
It suffices to cover exactly $r$ positions at the root, as smaller prescriptions can be extended.

Set $l=\lceil\log(k+2)\rceil$.
If $q>l$, try every cut of the ordered buckets into two intervals, recursively assigning $\lfloor q/2\rfloor$ targets to the first and $\lceil q/2\rceil$ to the second.
Skip intervals too short for these counts.
For an injective map some cut has these counts.
Pull back each combination of the two strings by the map.
This proves coverage by induction once we handle the leaves.

At a leaf the reduced universe has at most $2l^2$ positions.
Greedily choose a binary string covering the largest number of still uncovered prescriptions on $q$ positions.
Averaging over all strings shows that at least a $2^{-q}$ fraction are covered each time.
There are at most $(4l^2)^q$ prescriptions, so $2^q l^{O(1)}$ strings suffice.
Find each by scanning all strings and prescriptions, testing coverage against the strings already chosen.
This costs $2^{O(l^2)}$ time per leaf table and polynomial space since $2^l=O(k)$.
Tables depend only on $q$ and may be reused.

The first choice of a map costs a polynomial factor in $a+k$.
At a later node of size $q$, its input universe has size $O(q^2)$ because its parent had at most $2q+1$ targets.
Maps and cuts there take $O(\log(q+1))$ bits to specify.
For $r>l$, there are $O(r/l)$ leaves and the total of these logarithmic costs is $O((r/l)\log(l+1))$.
Indeed, at distance scale $2^j l$ there are $O(r/(2^j l))$ nodes with sizes in $[2^j l,2^{j+1}l)$, each costing $O(j+\log(l+1))$ bits.
The same bound covers the polynomial factors in the leaf list sizes.
The leaf target counts sum to $r$.
For $r\le l$ there is just the first map and one leaf.
Enumerating choices and products depth first thus gives the stated time, including the $2^{O(l^2)}$ preprocessing, and polynomial space.
\end{proof}

\subsection{Selecting connected sets}

\begin{lemma}\label{lem:selector}
For the guessed $s$ one can enumerate sets $U\subseteq V\setminus T$ in total time
\[
 O^*\bigl(10^s e^{k/5}2^{o(k)}\bigr)
\]
and polynomial space.
For the witness branch with the correct $s$, some output contains $A$ and avoids $B$.
\end{lemma}
\begin{proof}
Include in every output all connected strict sets of boundary size one.
They can be found by starting at each vertex in \cref{lem:code} and are safe by \cref{lem:one}.
The remaining objects are the connected strict sets of boundary size $b$ with $2\le b\le s$.
Give such an object weight $b$.
The \emph{desired} objects are the components of $G[A]$ of weight at least two.
By \cref{lem:components} these are among our objects, and their weights sum to at most $s$.
An object is \emph{bad} if it meets $B$.
There are at most $hD_b$ bad objects of weight $b$, where $h=3k$, by \cref{lem:code}.

For $b\le b_0=\lfloor\log n\rfloor$ place the indices of weight $b$ into $M_b=hD_b$ buckets.
Use distinct index positions across all these weights, one common affine permutation, and reduction modulo the corresponding $M_b$.
Buckets for different weights are distinct.
All indices and moduli involved have polynomial size in $n+k$, since $D_b\le n^2$ here.
For $b>b_0$ give every index its own bucket, so $M_b=nD_b$.
Such a bucket can be named with polynomially many bits.

Suppose there are $t$ desired objects.
A desired object of weight $b\le b_0$ shares a bucket with at most one bad object in expectation, by summing the collision probabilities over the bad objects of that weight.
For larger weights it shares its bucket with none.
Some permutation therefore gives at most $t$ colliding desired--bad pairs in total.
We try every permutation in the family.

For each permutation enumerate every subset $S$ of buckets of total weight $w\le s$, giving each bucket the weight of its indices.
For the small weights use \cref{lem:binary} on the valid indices in these buckets with
\[
 r=2|S|+s-w\le s.
\]
Include the objects whose bit is one.
For the large weights decode just the indices in $S$ and include every valid object.
Together with the sets of boundary size one this specifies $U$ by taking the union.

For the good permutation, consider the set $S$ of buckets containing desired objects.
Merging repeated choices of the same bucket saves at least $2(t-|S|)$ in total weight.
Thus $s-w\ge2(t-|S|)$ and $r\ge2t$.
At most $t$ bad objects occur in the selected buckets.
We may prescribe a one for each small desired object and a zero for each small bad object there.
Every large object selected in this case is desired.
This proves the guarantee, including $t=0$.

For the running time, sum the string costs over the bucket subsets.
Suppressing a uniform factor $2^{o(k)}$ and polynomial factors, we obtain
\begin{align*}
 \sum_{S:\,w\le s} 4^{|S|}2^{s-w}
 &\le 10^s\prod_{b=2}^s(1+4\cdot 10^{-b})^{M_b}\\
 &\le 10^s\exp\left(\sum_{b=2}^s 4M_b\,10^{-b}\right).
\end{align*}
The small weights contribute to the exponent at most
\[
 h\sum_{b\ge2}4\cdot 4^{b-2}10^{-b}=h/15=k/5.
\]
The large weights contribute $O(n(4/10)^{b_0})=O(1)$.
Enumerate each subset in increasing bucket order by extending only with buckets that still fit.
The indices of each weight form an interval, so finding the next extension takes polynomial time even for large weights.
Every partial subset is itself counted.
The recursion stores at most $s$ bucket names, and the binary strings have polynomial length.
This proves the resource bounds.
\end{proof}

\section{Paying for disagreements}\label{sec:boolean}

Fix an output of the list search and its optional set $U$.
For each $i\in D(v)$ introduce a Boolean variable $x_{vi}$.
Use the constant zero for all missing variables.
Impose the following hard constraints.
\begin{itemize}
\item At each vertex at most one variable is true.
At each vertex outside $U$ at least one is true.
\item Every positive pin for label $i$ at $v$ requires $x_{vi}=1$ and every negative pin requires $x_{vi}=0$.
\item For each request $uv$ and each label $i$, impose $\neg x_{ui}\lor\neg x_{vi}$.
\end{itemize}
These constraints are clauses of width at most two, as each list has size at most two.
An empty required list means failure.
A vertex with no true variable is null.
In particular all vertices in $T$ have public labels and the representatives have their own labels.

For each edge with an endpoint outside $U$, orient it once, from such an endpoint.
For an edge inside $U$ use both directions.
Each chosen direction $v\to u$ contributes one soft clause
\[
 \neg x_{vi}\lor x_{ui}
 \qquad\text{for each }i\in D(v).
\]
Count violations with multiplicity.
A public tail pays one exactly when its state differs from the head's.
A null tail pays zero.
Hence every disagreement costs at least one.
It costs two precisely when the endpoints are both optional and have distinct public labels, as for the last triangle in \cref{sec:example} if all vertices outside $T$ are optional.

On the witness branch with $A\subseteq U$ and $U\cap B=\varnothing$, all hard clauses hold for the witness and the double charge never occurs.
Thus a cost at most $k$ suffices on this branch.
On any branch an assignment of cost at most $k$ satisfying all hard clauses gives a multicut of size at most $k$ by deleting the disagreements.

\subsection{Half-integral optimization}

We use the approach of branching above a half-integral relaxation for \textsc{Almost 2-Sat}~\cite{ioy,iwy}.
We give the details for the mixture of hard and soft clauses and the particular lower bound needed here.

A literal has a value in $[0,1]$ and complementary literals have values summing to one.
Allow constants zero and one and pad a unit clause by zero.
For a clause with literal values $a,b$ put
\[
 f(a,b)=\max\{0,1-a-b\}.
\]
Hard clauses require zero penalty.
Let $\LP$ be the minimum sum of the soft penalties subject to these conditions.

\begin{lemma}\label{lem:lp}
One can find a half-integral optimum of this relaxation or certify infeasibility in polynomial time.
If a Boolean solution to the hard clauses exists, then for any half-integral optimum there is a minimum-cost Boolean solution agreeing with all its integral entries.
\end{lemma}
\begin{proof}
Take a vertex per literal, with the source and sink representing one and zero.
For each clause $a\lor b$, using literal names also for their values, add arcs $\bar a\to b$ and $\bar b\to a$.
Give each arc capacity one for a soft clause and capacity one plus twice the number of soft clauses for a hard clause.

For any feasible fractional assignment, cut by putting on the source side the literals of value at least a common uniform threshold in $(0,1)$.
Each of the two arcs of a clause crosses forward with probability $f(a,b)$.
No hard arc crosses, and the expected cost is twice the fractional objective.
Conversely, for a cut avoiding hard arcs let $y_a$ indicate membership on the source side.
Set
\[
 x_a=\tfrac12(y_a+1-y_{\bar a}).
\]
These values are half-integral, complement each other and respect the constants.
Moreover,
\[
 2 f(x_a,x_b)\le
 \max\{0,y_{\bar a}-y_b\}+\max\{0,y_{\bar b}-y_a\}.
\]
The right-hand side counts the crossing arcs of the clause.
A minimum cut therefore yields an optimum, or certifies infeasibility if it uses a hard arc.
The augmenting procedure of \cref{lem:shore} takes polynomial time with these capacities.

For the second claim let $x$ be a half-integral optimum and $z$ a minimum Boolean solution.
Override $z$ by $x$ at every integral entry of $x$, giving $z'$.
Define $x'$ by $2x'+z'=2x+z$ coordinatewise.
For a literal $a$, the following table gives the new values from $j_a=2x_a+z_a$.
\[
\begin{array}{c|cccc}
 j_a&0&1&2&3\\ \hline
 x'_a&0&1/2&1/2&1\\
 z'_a&0&0&1&1
\end{array}
\]
The table respects constants and complementation.
For a clause, $1-x'_a-x'_b$ and $1-z'_a-z'_b$ cannot have opposite strict signs, as the table shows.
Consequently
\[
 2f(x'_a,x'_b)+f(z'_a,z'_b)
 =\max\{0,3-j_a-j_b\}
 \le 2f(x_a,x_b)+f(z_a,z_b).
\]
Both new assignments obey the hard constraints.
Summing over the soft clauses and using optimality of $x$ gives optimality of $z'$.
\end{proof}

Choose an unfixed variable and test both settings by adding a hard unit clause.
If one preserves $\LP$, use that setting alone.
Indeed, its pinned half-integral optimum is also optimal before pinning, so \cref{lem:lp} applies.
Otherwise branch on both settings.
Every feasible child then increases $\LP$ by at least $1/2$.
Prune infeasibility and values above $k$, and evaluate the assignment when all variables have been fixed.
Starting with $\LP\le k$ this takes $O^*(2^{2k-2\LP})$ time and polynomial space.
A final failed level costs at most a factor two, and all chains of forced choices have polynomial length.

\begin{lemma}\label{lem:variation}
For every feasible relaxation at a list-search output, $2\LP\ge\Lambda$.
\end{lemma}
\begin{proof}
For a fractional optimum, write $x_v=(x_{vi})_{i\in W}$.
The sum of its entries is at most one and is one at vertices outside $U$.
A direction $v\to u$ costs $\sum_i\max\{0,x_{vi}-x_{ui}\}$.
When $v$ is required, this is at least half of $\|x_v-x_u\|_1$ since the sum at $v$ is at least that at $u$.
Two directions pay the full distance.

For each label $i$ and every threshold $\theta\in(0,1)$, the shore $\{v:x_{vi}\ge\theta\}$ meets all final pins for $i$.
Its mean boundary over $\theta$ is $\sum_{uv\in E}|x_{vi}-x_{ui}|$, at least the final price for $i$.
Summing over labels proves the claim.
\end{proof}

\section{The algorithm and its running time}

\mainresult*

\begin{proof}
Apply the compression procedure of \cref{sec:labels}.
In each test try every nonempty $W\subseteq T$ and every $0\le s\le k$.
Set $\beta=2k-s$ and compute the initial price sum $\ell$.
Skip choices with $\ell>\beta$.
For every optional set from \cref{lem:selector} and every integer $0\le\Delta\le\beta-\ell$, run the restricted search of \cref{lem:leaves}.
At each output solve the Boolean instance of \cref{sec:boolean}.
Return the first multicut obtained, reporting failure if all choices fail.

Every reported cut is feasible.
On a yes-instance the labeling of \cref{lem:witness} determines $W,s$ and the witness branch.
The choice of $\Delta$ is available by \eqref{eq:price}.
The set $B$ in \eqref{eq:target} satisfies the hypotheses of \cref{lem:selector}.
For its guaranteed output $U$ the witness branch survives and the Boolean instance has cost at most $k$.
Thus every compression test is exact.
The prefix argument ensures that each successful test returns an optimum for that prefix.

For a fixed choice of the parameters, \cref{lem:variation} and $\Lambda\ge\ell+\Delta$ bound the time per output by $O^*(2^{2k-\ell-\Delta})$, including immediate rejection.
This factor is at least one.
Multiplying by the search bound, the time for one search including every failed branch is at most a polynomial factor times
\begin{align*}
 (4/3)^\beta(128/9)^\Delta 2^{2k-\ell-\Delta}
 &= 4^k(4/3)^\beta 2^{-\ell}(64/9)^\Delta\\
 &\le 4^k(256/27)^\beta(9/128)^\ell .
\end{align*}
If $|W|\ge2$, connectivity forces each initial price to be at least one.
The singleton choices contribute only a polynomial factor.
Thus summing $(9/128)^\ell$ over $W$ costs at most
$|T|+(137/128)^{k+1}$.
For the optional sets we use $\beta=2k-s$ and $256/27<10$, giving
\[
 (256/27)^\beta 10^s
 \le (2560/27)^k .
\]
There are polynomially many choices of $s,\Delta$ and polynomially many compression tests.
By \cref{lem:selector} the total bit time is at most
\[
 O^*\left(
 \left(4\cdot\frac{137}{128}\cdot\frac{2560}{27}\cdot e^{1/5}\right)^k
 2^{o(k)}
 \right).
\]
The base in parentheses is strictly below $512$, since $e^{1/5}<5/4$ by the exponential series.
This absorbs the subexponential factor.
All searches run depth first, processing the optional sets one at a time.
The only precomputed tables have polynomial size.
Each cut is returned by its original edge identities, so parallel edges require no change.
\end{proof}

\end{document}